\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl,etoolbox,float,fancyvrb}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\pf}[1]{\leavevmode\phantomsection\label{proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{#1}, \hyperref[proof:#1]{proof on p.~\pageref*{proof:#1}}}
\newcommand{\dd}{\mathrm d}

\newcommand{\diver}{\operatorname{div}}
\newcommand{\area}{\mathcal L^2}
\newcommand{\len}{\mathcal H^1}
\newcommand{\vp}{\varphi}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={The geometry and continuity of Brown measures for free variables with algebraic laws}}
\title[The geometry of Brown measures]{The geometry and continuity of Brown measures for free variables with algebraic laws}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
The Brown measure of a rational matrix expression in free bounded self-adjoint variables with algebraic Cauchy transforms splits into area, arc and atomic parts. We require bounded inverses. There are finitely many arcs and atoms, and the two densities are piecewise real analytic and semialgebraic. Both area and arc mass occur for the scalar polynomial $X(Y+c)$ even for a free semicircular pair and every sufficiently small nonzero real $c$.

The Brown measure varies locally H\"older continuously in the coefficients for the first Wasserstein distance, even when atoms appear. After subtraction of the atomic terms the potential is locally H\"older continuous. For free group matrices the Fuglede--Kadison determinant is semialgebraic in the coefficients and algebraic at algebraic inputs.
\end{abstract}
\maketitle

\section{Where can the mass lie?}
Let $X_1,\dots,X_d$ be free bounded self-adjoint elements of a finite von Neumann algebra with faithful tracial state $\tau$. Assume each law is algebraic, meaning that the germ at infinity of $\tau((w-X_i)^{-1})$ is algebraic over $\C(w)$. The class includes semicircular and finitely supported laws. It also gives free Haar unitaries. The products of disjoint pairs of free symmetric signs are free and Haar, since their nonzero powers are reduced centred words.

For a square matrix $A$ of order $b$ over the algebra put $\vp=b^{-1}\Tr\otimes\tau$. Its Brown measure \cite{brown} $\mu_A$ is the probability measure with logarithmic potential
\[
 U_A(z)=\vp(\log |zI-A|),\qquad \Delta U_A=2\pi\mu_A .
\]
We use the distributional Laplacian. A rational expression may use matrix operations and adjoints. Every inverse in its evaluation must exist as a bounded operator. In discussing coefficients we fix the expression and regard real and imaginary parts as real parameters.

\begin{maintheorem}\label{structure}
For every such expression $A$ in the $X_i$ there is a finite semialgebraic partition of the plane into open regions, smooth arcs and points. On these pieces respectively,
\[
         \dd\mu_A=f\,\dd\area,\qquad
         \dd\mu_A=g\,\dd\len,\qquad
         \mu_A(\{a\})=m_a .
\]
Here $\area$ is area and $\len$ is length. Both densities are nonnegative real analytic semialgebraic functions on their pieces. In particular the support is semialgebraic. After subtracting $\sum m_a\log|z-a|$, the potential extends to a locally H\"older continuous function. The diffuse part has finite logarithmic energy.
\end{maintheorem}

\begin{maintheorem}\label{continuity}
On the open coefficient domain of a fixed rational expression the map $A\mapsto\mu_A$ is locally H\"older continuous for $W_1$, the first Wasserstein distance. The exponent and constant can be chosen uniformly on compact subsets. The coefficient domain, the graphs of Brown support and operator spectrum, and the function $(A,z)\mapsto\mu_A(\{z\})$ are semialgebraic.
\end{maintheorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,scale=.98]
\definecolor{edge}{RGB}{5,108,96}
\definecolor{pt}{RGB}{162,56,27}
\fill[MidnightBlue!7] (0,0) circle (1.39);
\draw[MidnightBlue!45] (0,0) circle (1.39);
\foreach \a in {0,45,...,315}{
\draw[->,MidnightBlue] (\a:.58)--(\a:1.08);
\draw[->,MidnightBlue!55] (\a:.15)--(\a:.39);
}
\draw[very thick,edge] (5,0) circle (1.39);
\foreach \a in {0,45,...,315}{
\draw[->,edge] ([shift={(\a:1.48)}]5,0)--([shift={(\a:1.91)}]5,0);
}
\node[edge] at (5,0) {$F_-=0$};
\fill[pt] (10,0) circle (2.5pt);
\draw[pt,dashed] (10,0) circle (.76);
\foreach \a in {0,45,...,315}{
\draw[->,pt,thick] ([shift={(\a:.16)}]10,0)--([shift={(\a:.69)}]10,0);
\draw[->,pt] ([shift={(\a:1.1)}]10,0)--([shift={(\a:1.34)}]10,0);
}
\node[text=MidnightBlue] at (0,-2.3) {$\diver F/(2\pi)=1/\pi$};
\node[text=edge] at (5,-2.3) {$(F_+-F_-)\cdot n/(2\pi)=1/(2\pi)$};
\node[text=pt] at (10,-2.3) {$rF(rv)=v\quad (|v|=1)$};
\end{tikzpicture}
\caption{Three terms of a single Brown measure. Take the direct sum of a standard circular element, a Haar unitary and zero, giving each picture weight $1/3$. The fields drawn separately are the gradients of their potentials. On the unit disk the first field is $z$, while the second is zero inside and $z/|z|^2$ outside. The last field is $z/|z|^2$ throughout the punctured plane. Differentiation only on open pieces would lose two thirds of the mass.}\label{fig}
\end{figure}

\tableofcontents
\begin{center}
\small\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.3\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\\midrule
Brown measure&Theorem~\go{structure}. The jump formula is Lemma~\go{jump}, and Lemma~\go{atoms} detects point masses.\\
A scalar mixed law&Theorem~\go{mixedlaw}. The real mass is bounded below by Lemma~\go{signature}.\\
Coefficient dependence&Theorem~\go{continuity} and the uniform estimate of Proposition~\go{regularization}.\\
Free group determinants&Theorem~\go{determinant} gives the determinant with either convention at a kernel.\\
Singular mass&Corollary~\go{singularmass} bounds the increase of the singular and atomic parts.\\
Rational substitutions&Proposition~\go{trace} gives the parameter domain and traces.\\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{Earlier results.}
Anderson \cite[Theorem 1]{and} proved preservation of algebraicity under matrix polynomials in free variables. We need matrix entries of mixed resolvents with parameters and give a direct proof in this setting. Hermitization for Brown measures is developed by Belinschi, \'Sniady and Speicher \cite{bss}. Collins, Kitagawa, Miyagawa, Yuan and Zhong \cite[Theorems 1.3 and 1.5]{gue} establish the support theorem and a computation of the regularized potential for semicircular polynomials. Our conclusions concern the decomposition of the limiting law, including singular mass, and its dependence on coefficients. The circular law in Figure~\ref{fig} follows, for example, from \cite{hl}. Throughout, a semialgebraic set is given by a finite Boolean combination of real polynomial equalities and inequalities. We use projection, cell decomposition, dimension of frontiers and one-variable growth for these sets \cite{bcr}.
\section{The parameters in a resolvent}

\begin{lemma}\label{mixed}
For a self-adjoint matrix polynomial $P$ and matrix polynomial $B$ of the same order, each entry of
\[
              (\mathrm{id}\otimes\tau)\big(B(w-P)^{-1}\big)
\]
is semialgebraic jointly in the real coefficient parameters and $w$ in the upper half-plane. Here $P$ is written in self-adjoint coordinates, so the coefficients range over a real vector space.
\end{lemma}
\begin{proof}\pf{mixed}
We first evaluate all words read by a finite system of matrices $M_i$. Include the letter $X_0=1$. For a small scalar $s$ let
\[
 H=\sum_{q\ge0}s^q\sum_{i_1,\ldots,i_q}
             M_{i_1}\cdots M_{i_q}\tau(X_{i_1}\cdots X_{i_q}).
\]
Let $K_i(v)=\sum_{n\ge1}\kappa_n(X_i)v^n$ be the free cumulant series. Decomposition of a noncrossing partition at the block containing its first position gives
\[
            H=I+\sum_i K_i(sM_iH).
\]
Indeed the $n$ letters of this block have the same index by freeness and each is followed by an independently filled interval, including the final tail. The same scalar identity for the moment series $M(v)$ gives $M(v)=1+K_i(vM(v))$. Thus $K_i$ is convergent and algebraic by local inversion of $vM(v)$ at zero. For the constant letter $K_0(v)=v$.

Evaluation of a convergent algebraic germ on small complex matrices is semialgebraic. On a small disk the scalar branch is semialgebraic by taking the simple roots off the finite discriminant set and closing the chosen local branches. Its fixed derivatives are semialgebraic as well. Conjugate to Jordan form and use the finitely many derivatives required on each block. Existence of a conjugating matrix is a real polynomial condition with auxiliary variables. This proves the assertion by projection. The equation for $H$ has identity derivative in the unknown after moving all terms to one side at $s=0$. Its unique solution near $I$ is therefore analytic and semialgebraic jointly with the matrix parameters near any fixed finite tuple.

Pad the words of $B,P$ with the constant letter to one common positive length $D$. Use paths of $D$ edges for each monomial, putting its scalar coefficient on the first edge and $1$ on the rest, with disjoint internal vertices. From an initial copy of the indices pass once through $B$ to the ordinary indices and then repeatedly through $P$. The matrices $M_i$ are the transition matrices of the labelled edges, adding weights on parallel edges. The indicated corner of $H$ is
\[
          s^D(\mathrm{id}\otimes\tau)\big(B(I-s^D P)^{-1}\big).
\]
Set $w=s^{-D}$. This proves the claim on a nonempty open set for large $w$. The real and imaginary parts are real analytic on the connected parameter domain with $\Im w>0$. A real analytic function semialgebraic on an open subset satisfies a nonzero polynomial relation there and hence throughout. Away from leading coefficient and discriminant zeros of a square-free relation it selects one ordered real root on each connected component. There are finitely many components, and closing the graph relative to the domain recovers the exceptional set by continuity. This proves the lemma.
\end{proof}

\begin{proposition}\label{trace}
The domain of bounded evaluation of a rational expression is semialgebraic, as are the traces of its entries there and the graph of the operator spectrum for square expressions.
\end{proposition}
\begin{proof}\pf{trace}
For a square polynomial matrix $D$, apply Lemma~\ref{mixed} to $P=D^*D$. An open interval misses the support of its spectral law if and only if the negative imaginary part of the scalar Cauchy transform tends to zero at every point of the interval from vertically above. Indeed the Poisson kernel at height $t$ dominates $(2t)^{-1}$ on an interval of radius $t$. A finite positive measure with zero symmetric density everywhere on an interval vanishes there, by the differentiation theorem. Faithfulness identifies support with spectrum. In a finite von Neumann algebra $D$ is invertible precisely when $D^*D$ has a gap containing zero, by polar decomposition. This condition is semialgebraic since limits and interval quantifiers can be expressed over the reals.

Every expression on its evaluation domain can be written as a polynomial block $B+C D^{-1}E$ with polynomial $C,D,E$ and $D$ invertible there. To see this, introduce unknowns for successive intermediate outputs acting on an input column. Sums and products concatenate the systems in triangular order. Inverting the output adjoins the former input to the unknowns and prescribes the former output. The new system is invertible precisely when its Schur complement, the former expression, is invertible. Adjoint operations can first be moved to the leaves. This construction tests each inverse in turn, retaining all earlier domain conditions.

Now $D^{-1}=(D^*D)^{-1}D^*$. Move finite factors cyclically inside the trace of each entry and use Lemma~\ref{mixed} at $w\to0$ from above on the invertible domain. Individual indices can be selected by matrix units. Finally apply the domain test to $(zI-A)^{-1}$.
\end{proof}

\section{Recovering the singular part}
For $Z=zI-A$ and $t>0$ put
\[
       U_t(z)=\tfrac12\vp\log(Z^*Z+t^2 I),\qquad F_t=\nabla U_t .
\]
For differentiation identify the plane with real coordinates $x,y$. Tracial differentiation gives
\[
 (\partial_x-i\partial_y)U_t=\vp((Z^*Z+t^2 I)^{-1}Z^*),\qquad
 \Delta U_t=2t^2\vp\left((Z^*Z+t^2 I)^{-1}(ZZ^*+t^2 I)^{-1}\right)\ge0 .
\]
For the second identity differentiate the first by $\partial_x+i\partial_y$ and use $I-Z(Z^*Z+t^2 I)^{-1}Z^*=t^2(ZZ^*+t^2 I)^{-1}$. Consequently $F_t$ is semialgebraic jointly with $t,z$ and the coefficients.

\begin{lemma}\label{gradient}
The distributional gradient $F=\nabla U_A$ has a semialgebraic representative, jointly with the coefficients. It is locally in $L^q$ for every $1\le q<2$.
\end{lemma}
\begin{proof}\pf{gradient}
Write $\mu_t=\Delta U_t/(2\pi)$. The expansion at infinity $F_t(z)=z/|z|^2+O(|z|^{-2})$ and the divergence theorem give total mass one. For fixed $A,t$ the density is smooth and $O(|z|^{-4})$ at infinity. Its logarithmic potential equals $U_t$ by the asymptotic $\log|z|+o(1)$ and harmonic uniqueness. Thus $F_t=K*\mu_t$ with $K(v)=v/|v|^2$.

The potentials decrease to $U_A$ and converge locally in $L^1$ by local integrability of logarithmic potentials. Hence $\mu_t$ tends weakly to $\mu_A$. The fields converge locally in $L^q$ to $K*\mu_A$ for $q<2$. Indeed cutting the kernel off near zero costs at most its $L^q$ norm there by Minkowski, and the bounded continuous remainder passes to the limit. For each fixed parameter and point, the components of $F_t$ have extended limits by one-variable semialgebraicity. They are finite and represent $K*\mu_A$ almost everywhere by the norm convergence. Assign zero where a finite limit fails. This prescription is semialgebraic.
\end{proof}

\begin{lemma}\label{atoms}
At every $a$ the unique scalar $m$ for which
\begin{equation}\label{dilate}
            \lim_{r\downarrow0} rF(a+rv)=m\,v/|v|^2
\end{equation}
holds on a dense subset of $1<|v|<2$ is $\mu_A(\{a\})$. This mass is semialgebraic jointly with $a$ and the coefficients. There are finitely many atoms.
\end{lemma}
\begin{proof}\pf{atoms}
Dilation of the convolution gives convergence in $L^1$ on the annulus. Each source point different from $a$ escapes to infinity under dilation, and the integral of a translate of $|K|$ on the annulus is bounded uniformly in the translate. The source at $a$ gives exactly the right side of \eqref{dilate}. The extended pointwise limits exist by semialgebraicity, so the formula holds almost everywhere. A dense semialgebraic subset of an open set has complement of smaller dimension, proving uniqueness. Density is a first-order condition over the reals. The positive mass set in each plane is countable and semialgebraic, hence finite.
\end{proof}

\begin{lemma}\label{jump}
On an open piece where $F$ is analytic the area density is $\diver F/(2\pi)$. After finite subdivision of the separating arcs, $F$ has continuous finite traces from the two sides of each open arc, with length density
\begin{equation}\label{normal}
                   g=(F_+-F_-)\cdot n/(2\pi),
\end{equation}
where $n$ points from the minus to the plus side.
\end{lemma}
\begin{proof}\pf{jump}
Choose a finite analytic semialgebraic decomposition for $F$. Flatten a regular arc by writing $y=\phi(x)+h$. On either side let $J=F_y-\phi' F_x$ in these coordinates, where the subscripts denote the two components. Then
\[
               \partial_h J=\diver F-\partial_x(F_x(x,\phi(x)+h)).
\]
Both the nonnegative divergence on the open side and $F_x$ are locally integrable up to the arc, the first by the finiteness of the measure. Thus for a smooth test function in $x$ supported in the coordinate interval, its integral against $J(\cdot,h)$ has a finite limit as $h$ tends to zero from that side. The curl of $F$ is zero. The same argument for the rotated field therefore gives a distributional trace for $F_x+\phi' F_y$.

For either combination compactify its values by $v\mapsto v/\sqrt{1+v^2}$. The frontier of its graph from an open side has dimension at most one, so over the arc its fibres are finite except at finitely many points. Each fibre of cluster values is connected, by taking nested connected one-sided neighbourhoods, hence a singleton there. This gives a continuous extension in compactified values after deleting those points. Infinite uncompactified limits cannot occur throughout an interval. On a compact subinterval they would have a fixed sign and diverge uniformly, contradicting the distributional trace. Semialgebraicity leaves only finitely many further points to remove. The two linear combinations recover both components by an invertible matrix.

Integrate by parts off a shrinking strip and use the continuous traces. This gives \eqref{normal} with respect to length. Vertical arcs use interchanged coordinates. All trace functions are semialgebraic and become analytic after finite subdivision. Only finitely many exceptional points were excluded.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{structure}]\pf{structure}
The two preceding lemmas give the measure on all pieces. Take the closures of the positive density loci and include the atoms to get the support.

On a bounded interval an integrable nonnegative semialgebraic function belongs to $L^{1+\eta}$ for some $\eta>0$, by the one-variable power expansions at its finitely many singularities. Each bounded arc splits into finitely many graphs of bounded slope over one of the coordinate axes. Apply the interval assertion there.

For an area density $f$ supported in a bounded box, put $E_L=\{f>L\}$ for $L\ge2$. Let $b_L(x)$ be the length of the vertical section of $E_L$. It is semialgebraic by uniform finite decomposition into intervals. Let $c_L(t)$ be the length of $\{x:b_L(x)>t\}$ and set $M(L)=\sup_{t>0}t c_L(t)$. Again these are semialgebraic. Since
\[
          L M(L)\le L\,\area(E_L)\longrightarrow0 ,
\]
we have $M(L)=O(L^{-1-\delta})$ for some $\delta>0$ by one-variable growth. Integrate $c_L(t)$ up to the height of the box, using the width of the box up to $L^{-2}$ and $M(L)/t$ thereafter. This gives $\area(E_L)=O(L^{-2}+L^{-1-\delta}\log L)$, proving the same improvement of integrability in dimension two.

Consequently the diffuse part $\nu$ satisfies $\nu(B(z,r))\le C r^\alpha$ uniformly for $0<r\le1$, with some $0<\alpha<1$, by H\"older's inequality. Indeed each bounded-slope graph contributes length at most a constant times $r$ in a disk. This estimate makes the negative logarithmic energy finite by integration in the radius. To compare potentials at points at distance $h$, subtract $\log h$ in both kernels on the union of their $2h$-disks. Integration there costs $O(h^\alpha)$, and outside, the kernel difference is bounded by a constant times $h$ divided by distance. Summing dyadic annuli gives the same bound.
\end{proof}

\begin{research}\label{question-1}
Can every compact nonsingular real algebraic oval occur as a whole connected component of the support of the length part of a Brown measure of a matrix over a complex free group ring? Which restrictions on an oval follow from positivity of the resolvent?
\end{research}

\section{H\"older continuity through changes of rank}
A compact set of coefficients in the domain can be covered by finitely many compact semialgebraic balls in the domain. Work on their union $\mathcal C$. The operator norms are bounded there.

\begin{proposition}\label{regularization}
For every bounded disk $D$ there are $C,\gamma>0$ depending on $D,\mathcal C$ and the expression such that
\[
      \sup_{A\in\mathcal C}\int_D (U_t-U_A)\,\dd\area\le C t^\gamma
                     \qquad (0<t\le1).
\]
\end{proposition}
\begin{proof}\pf{regularization}
Put $f_t=t\partial_t U_t=\vp(t^2(Z^*Z+t^2I)^{-1})$. This is a continuous semialgebraic function for $t>0$ with values in $[0,1]$. As $t\downarrow0$ it decreases to the normalized kernel dimension. For fixed $A$ this dimension is positive at only countably many shifts. Indeed eigenspaces at finitely many distinct eigenvalues form a direct sum with closed image by the polynomial projections from Lagrange interpolation, so their dimensions sum to at most one.

Enclose $D$ in a square. On horizontal sections of the square let $M(t)$ be the supremum of $h|I|$ over $A\in\mathcal C$, heights $y$, $0<h\le1$ and intervals $I$ where $f_t(x+iy)\ge h$. Then $M(t)$ is semialgebraic and tends to zero. Otherwise take a converging subsequence of the coefficients, heights, levels and endpoints with positive limiting level and length. For any fixed $s>0$, continuity and $f_s\ge f_t$ for $s\ge t$ give the limiting lower bound for $f_s$ throughout the interior of this interval. Letting $s\downarrow0$ contradicts countability.

Thus $M(t)\le C t^\delta$ with some $\delta>0$. Every horizontal superlevel set has at most a fixed number of interval components by cell decomposition with parameters. At level $t^{\delta/2}$ the total length is $O(t^{\delta/2})$. On the complement use the level itself. Integrate first over the square and then with respect to $\dd t/t$ from zero to the stated threshold.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{continuity}]\pf{continuity}
On each compact ball the expression is Lipschitz in operator norm, by the inverse identity and boundedness of the inverses. For coefficient distance $h$ the two regularized potentials differ uniformly on $D$ by $O(h/t^2)$ by tracial differentiation along the coefficient segment. Choose $t=h^{1/(2+\gamma)}$ in Proposition~\ref{regularization}. This gives a local $L^1(D)$ difference of potentials of order $h^{\gamma/(2+\gamma)}$.

Take $D$ sufficiently large to contain a fixed neighbourhood of the supports. For a 1-Lipschitz test function subtract its value at zero, cut it off in this disk and mollify at radius $\epsilon$. The uniform error on the supports is $O(\epsilon)$ and the Laplacian is $O(1/\epsilon)$ by cancellation. Pairing with the potentials and choosing $\epsilon=h^{\gamma/(4+2\gamma)}$ gives the Wasserstein bound by duality. Compactness gives a uniform choice by a finite cover, with distant pairs handled by bounded support.

Proposition~\ref{trace} and Lemma~\ref{atoms} give the claims about the domain, operator spectrum and point masses. To test if a disk misses Brown support, restrict the representative $F$ of Lemma~\ref{gradient} to its open continuity locus in the plane for the given coefficients. This locus is dense and has full area. Test whether on the disk the limits from that locus define a $C^1$ field with divergence zero. All these are first-order conditions over the reals, including continuity of the derivatives. If the measure vanishes there, its potential is harmonic and the representative agrees with the smooth gradient at every continuity point. Conversely such an extension represents the distributional gradient and gives zero measure there. Quantification over disks completes the proof.
\end{proof}

\begin{corollary}\label{rankstratum}
On any compact semialgebraic parameter set of constant rank, the integral of $\log s$ over the positive singular values of a fixed rational expression is H\"older continuous in the parameters, with a uniform power estimate on the small positive singular mass.
\end{corollary}
\begin{proof}\pf{rankstratum}
Apply the function $f_t$ of Proposition~\ref{regularization} to the given matrix in place of $Z$, and subtract the constant mass of its kernel. The resulting nonnegative functions decrease uniformly to zero by compactness and continuity. Their supremum is semialgebraic, hence $O(t^\gamma)$ for some $\gamma>0$. It bounds half the positive mass up to $t$. Subtract the kernel contribution times $\log t$ from the regularized potential. Integration in $t$ and comparison at a common regularization scale as above give the conclusion. For the comparison one can use a finite covering by balls in the evaluation domain, since only the two endpoints must have the same rank.
\end{proof}

\begin{corollary}\label{singularmass}
Let $S(A)$ be the mass of the part singular with respect to area and $M(A)$ the total mass of the atoms. For each fixed coefficient vector $a$ there are $C,\gamma>0$ such that for all nearby $b$,
\[
           S(A_b)\le S(A_a)+C|b-a|^\gamma,\qquad
           M(A_b)\le M(A_a)+C|b-a|^\gamma.
\]
\end{corollary}
\begin{proof}\pf{singularmass}
Take a fixed box containing the supports in its interior. The complement in the box of the open set where the representative from Lemma~\ref{gradient} is locally $C^1$ contains the singular part. These exceptional sets form a semialgebraic family of dimension at most one in each plane. Their $r$-neighbourhoods have area $O(r)$ uniformly in the parameters for $0<r\le1$. Indeed split the regular arcs according to which coordinate derivative along the arc has greater absolute value, breaking ties in favour of the first. Semialgebraic cell decomposition over the parameters and this coordinate expresses the pieces as uniformly finitely many graphs of slope at most one and points. Each graph on a bounded interval needs $O(1/r)$ disks of radius $2r$. Singular points and endpoints have uniformly bounded cardinality by the same decomposition. Equivalently one may apply this argument to a stratification of the family with the projection onto parameter strata of constant rank.

Couple the measures at $a,b$ at cost $W_1$. At most $W_1/r$ of the mass travels more than $r$. Of the remaining mass reaching the exceptional set at $b$, at most $S(A_a)$ comes from the old singular part. The area density at $a$ lies in $L^{1+\eta}$ by Theorem~\ref{structure} and its proof, so the rest costs $O_a(r^{\eta/(1+\eta)})$. For atoms use the uniformly finite point sets of Lemma~\ref{atoms} and the diffuse disk estimate at $a$. Take $r=\sqrt{W_1}$ when the distance is positive and use Theorem~\ref{continuity}.
\end{proof}
\section{Determinants on a free group}
Here the potential has a further property. For a square matrix $T$ use the unnormalized matrix trace $\mathcal T=\Tr\otimes\tau$ and put
\[
  D(T)=\exp\mathcal T\log|T|,\qquad
  D^+(T)=\exp\int_{(0,\infty)}\log s\,\dd\mathcal T(1_{[0,s]}(|T|)).
\]
Thus $D$ vanishes at a nonzero kernel and $D^+$ omits that kernel. The convention for the empty integral gives $D^+(0)=1$.

\begin{maintheorem}\label{determinant}
For matrices over the complex group algebra of a finitely generated free group of fixed size and support, both determinants are semialgebraic functions of all coefficients, defined over the real algebraic numbers. The second determinant is strictly positive. The conclusions also hold on the domain of bounded rational expressions in the generators and their adjoints. In particular both values are algebraic at algebraic coefficients. For $A$ of order $b$,
\[
                   \exp(b U_A(z))=D(zI-A).
\]
\end{maintheorem}

For rational group-ring coefficients, Kassel and Reutenauer \cite[Theorem 1.1]{kr} established algebraicity of the formal exponential of the cyclic trace series. Our formula works with all complex parameters simultaneously. It selects the positive branch before taking a real limit at the singular matrix.

\begin{proof}\pf{determinant}
First take $T=\sum_{i=0}^d A_i u_i$ for free generators $u_1,\ldots,u_d$ and $u_0=1$. Let $H$ be its self-adjoint dilation with $T$ in the upper right. Join each column vertex $g$ to row vertices $a_i g$ by edges of colour $i$, where $a_i$ denotes the group letter and $a_0=1$. Contracting the identity edges gives the free tree. Write $X,Y$ for the row and column diagonal blocks at one site of $(tI-iH)^{-1}$, and $X_i,Y_i$ for those at the endpoints after deleting their incident edge of colour $i$. For $t>0$ these blocks are positive definite since the diagonal terms come from $t(t^2 I+H^2)^{-1}$. By translation and Schur complementation,
\begin{align*}
 X_i^{-1}&=tI+\sum_{j\ne i} A_jY_jA_j^*,&
 Y_i^{-1}&=tI+\sum_{j\ne i} A_j^*X_jA_j,\\
 X^{-1}&=tI+\sum_j A_jY_jA_j^*,&
 Y^{-1}&=tI+\sum_j A_j^*X_jA_j .
\end{align*}
These equations select a unique positive solution. For two solutions bound each branch block above and below by the corresponding block of the other times $c$ and $1/c$, taking the least $c\ge1$. If $c>1$, the term $tI$ makes both comparisons strict after substitution and inversion. Finitely many positive definite blocks then permit a smaller $c$. Hence the blocks are semialgebraic by projection, and the equations use only rational constants in real coordinates.

The determinant formula is
\begin{equation}\label{tree}
 \exp\mathcal T\log(t^2 I+T^*T)
 =\frac{\det X^{-1}\det Y^{-1}}{\prod_i\det(I+X_i A_iY_i A_i^*)}.
\end{equation}
To check it, differentiate logarithms. On the right, in the numerator use the last two sums. The differential in $Y_i$ there is $\Tr A_i^* X A_i\,\dd Y_i$. In the denominator the same differential occurs because
\[
           (I+X_i A_iY_iA_i^*)^{-1}X_i=X .
\]
The $X_i$ terms cancel by the corresponding identity for $Y$ and cyclic invariance of determinants. The explicit derivative is $\Tr X+\Tr Y$, also the derivative on the left by polar decomposition. Both sides divided by $t^{2b}$ tend to one at infinity for order $b$. This proves \eqref{tree}. The square root and limit at zero give $D(T)$.

For an inverse letter use the Schur complement
\[
       \begin{pmatrix}A&U\\-V&u_j\end{pmatrix}
                 \longmapsto A+Uu_j^{-1}V .
\]
Use the same operation with pivot $I$ to split products. Both pivots have determinant one, as do the triangular shears by similarity to shears arbitrarily close to $I$. Multiplicativity \cite{fk} reduces polynomial determinants to affine ones. For the rational representation in Proposition~\ref{trace} divide by the determinant of the invertible corner.

The domain test uses only real algebraic data. For a polynomial corner $B$ the Poisson transform at $x$ and height $t$ is the $t$-derivative of the normalized $\log D((x+it)I-B^*B)$ given by \eqref{tree}. The interval test of Proposition~\ref{trace} isolates the support of $B^*B$. Apply it successively to the polynomial forms of the rational corners.

Finally apply $D$ to $t^2 I+T^*T$. The limit of
\[
             \frac{t}{2}\frac{\partial_t D(t^2 I+T^*T)}{D(t^2 I+T^*T)}
\]
is the unnormalized kernel dimension $k$. This is an integer for group matrices by the free-field rank theorem \cite[Theorem 1.1]{msy} and elimination of inverse letters, and hence also for bounded rational evaluations by the invertible corner formula for ranks. On each of these finitely many strata
\[
                   D^+(T)^2=\lim_{t\downarrow0}t^{-2k}D(t^2 I+T^*T).
\]
The limit is positive by Corollary~\ref{rankstratum} applied to the singleton parameter, and semialgebraic over the same field by quantification. This proves the theorem.
\end{proof}

\begin{corollary}\label{decision}
For matrices of bounded rational expressions in a free Haar tuple with algebraic coefficients, equality of Brown support and spectrum is decidable. The same holds for the universal assertion on a prescribed semialgebraic coefficient family over the real algebraic numbers for any fixed expression and matrix size.
\end{corollary}
\begin{proof}\pf{decision}
The equations of Theorem~\ref{determinant} give a finite real formula. For $Z=zI-A$, differentiate the positive determinant of $Z^*Z+t^2I$ and divide by $2b$ times that determinant to recover the two components of $F_t$. Derivatives and limits use first-order formulas. For the support test in Theorem~\ref{continuity}, the interior of the continuity locus suffices and is first-order definable. Use the invertibility test for the operator spectrum and eliminate the quantifiers in the assertion that the two sets agree.
\end{proof}

\section{Area and length in a single scalar polynomial}

\begin{maintheorem}\label{mixedlaw}
Let $X,Y$ be a free standard semicircular pair, or let $X,Y$ be the real parts of two free Haar unitaries. For every sufficiently small real $c\ne0$ the Brown measure of
\[
                              T_c=X(Y+c)
\]
has a nonzero area density and a nonzero length density on the real axis. It has no atoms. The mass of its singular part is $O(|c|^\gamma)$ for some $\gamma>0$ as $c\to0$, and its real mass is at least
\[
                \big|\,2\tau(1_{(-c,\infty)}(Y))-1\,\big| .
\]
For the free group example the lower bound is $2\arcsin|c|/\pi$ for $|c|<1$.
\end{maintheorem}

\begin{lemma}\label{signature}
For a bounded operator $T$ in a finite tracial von Neumann algebra and an injective self-adjoint $B$ satisfying $BT=T^*B$,
\[
       \mu_T(\R)\ge\big|\tau(1_{(0,\infty)}(B))-\tau(1_{(-\infty,0)}(B))\big|
\]
with trace normalized to one.
\end{lemma}
\begin{proof}\pf{signature}
Write $P(T,E)$ for the Haagerup--Schultz projection, using the invariant projection theorem in \cite[Theorem 2.2.2]{dk}. For an open half-plane $H$ above or below the real axis put $p=P(T,H)$. Hyperinvariance for $T\oplus T^*$, applied to the lower left block $B$ of a commuting matrix, gives
\[
             Bp=P(T^*,H)Bp.
\]
Indeed the projection of the direct sum is the sum of the projections by uniqueness. Adjoint and complementation of the two triangular corners give $P(T^*,H)=1-P(T,\C\setminus H^\#)$, where $H^\#$ denotes the reflected set $\{\bar z:z\in H\}$. This follows since taking the adjoint reflects Brown measure by conjugation and interchanges the roles of an invariant subspace and its orthogonal complement. As $H$ lies in the complement of its reflection, $pBp=0$.

The range of $p$ therefore has zero intersection with each of the positive and negative spectral subspaces of $B$. The dimension inequality bounds $\tau(p)=\mu_T(H)$ by the smaller of their traces. Add the two half-plane bounds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mixedlaw}]\pf{mixedlaw}
Put $B=Y+c$. Since $T_c=XB$, both $B$ and $-B$ satisfy the intertwining identity in Lemma~\ref{signature}. Use $B$ for $c>0$ and $-B$ for $c<0$. Symmetry and diffuseness give
\[
 \mu_{T_c}(\R)\ \ge\
 \big|2\tau(1_{(-c,\infty)}(Y))-1\big|
 =2\tau(1_{(0,|c|)}(Y)).
\]
For the Haar example the last expression equals
$2\pi^{-1}\int_0^{|c|}(1-t^2)^{-1/2}\,dt$ when $|c|<1$.

For every $z$, $T_c-z$ is a nonzero free polynomial in the semicircular case and a nonzero Laurent polynomial in the Haar case. By the free-field theorem \cite{msy}, eliminating inverse letters in the latter case, its kernel is zero. Corollary~\ref{rankstratum} at this single shift gives $U_{T_c}(z)>-\infty$, excluding atoms.

At $c=0$ the product of two free even elements is $R$-diagonal \cite[Theorem 15.17]{ns}. Its Brown measure is absolutely continuous by the Haagerup--Larsen formula \cite[Theorem 4.4]{hl}. Indeed the modulus is injective and nonconstant. Nonconstancy also follows by expanding $\tau((X^2Y^2)^2)$ by freeness, which gives variance $\operatorname{Var}(X^2)\tau(Y^2)^2+\tau(X^2)^2\operatorname{Var}(Y^2)>0$ for the squared modulus.

Corollary~\ref{singularmass} at $c=0$ now gives $S(T_c)\le C |c|^\gamma$. Thus for all sufficiently small nonzero shifts the area part has positive mass. Since there are no atoms, the real mass must come from the length densities in Theorem~\ref{structure}.
\end{proof}

\begin{research}\label{question-2}
For each $d,b,\ell\ge1$, what is the largest $\theta$ for which $W_1(\mu_A,\mu_B)\le C_{d,b,\ell}\|A-B\|_{\rm coeff}^{\theta}$ holds for all matrices of order $b$ over $\C F_d$ supported on words of length at most $\ell$ with Euclidean coefficient norm at most one? A single cyclic perturbation of a nilpotent Jordan block gives $\theta\le1/b$ by taking its $b$th roots, after a common rescaling.
\end{research}

\par\Needspace{7\baselineskip}


\begin{thebibliography}{99}\raggedright
\bibitem{and} G. W. Anderson. \href{https://arxiv.org/abs/1406.6664}{Preservation of algebraicity in free probability}.
\bibitem{bss} S. T. Belinschi, P. \'Sniady and R. Speicher. \href{https://arxiv.org/abs/1506.02017}{Eigenvalues of non-Hermitian random matrices and Brown measure of non-normal operators: Hermitian reduction and linearization method}.
\bibitem{bcr} J. Bochnak, M. Coste and M.-F. Roy. \emph{Real Algebraic Geometry}. Ergebnisse der Mathematik, vol.~36, Springer, 1998.
\bibitem{brown} L. G. Brown. Lidskii's theorem in the type II case. In \emph{Geometric methods in operator algebras}, Pitman Research Notes in Mathematics Series \textbf{123} (1986), 1--35.
\bibitem{gue} B. Collins, Y. Kitagawa, A. Miyagawa, W. Yuan and P. Zhong. \href{https://arxiv.org/abs/2611.12785}{Brown measures and spectral convergence for arbitrary GUE polynomials}. arXiv:2611.12785.
\bibitem{dk} K. Dykema and A. Krishnaswamy-Usha. \href{https://arxiv.org/abs/1907.10685}{Angles between Haagerup--Schultz projections and spectrality of operators}.
\bibitem{fk} B. Fuglede and R. V. Kadison. Determinant theory in finite factors. \emph{Ann. of Math.} \textbf{55} (1952), 520--530.
\bibitem{hl} U. Haagerup and F. Larsen. Brown's spectral distribution measure for $R$-diagonal elements in finite von Neumann algebras. \emph{J. Funct. Anal.} \textbf{176} (2000), 331--367.
\bibitem{kr} C. Kassel and C. Reutenauer. \href{https://arxiv.org/abs/1303.3481}{Algebraicity of the zeta function associated to a matrix over a free group algebra}. \emph{Algebra Number Theory} \textbf{8} (2014).
\bibitem{msy} T. Mai, R. Speicher and S. Yin. \href{https://arxiv.org/abs/1905.08187}{The free field: realization via unbounded operators and Atiyah property}.
\bibitem{ns} A. Nica and R. Speicher. \emph{Lectures on the Combinatorics of Free Probability}. London Math. Soc. Lecture Note Ser.~335, Cambridge University Press, 2006.
\end{thebibliography}
\end{document}